\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Certified Tight Bounds on the Backward-Shift Operator Norm on H6(D)},
  pdfauthor={Yizhe Sun},
  pdfsubject={Backward shift operator, Hardy spaces, H6(D), H4(D), harmonic sum-of-squares, Putinar Positivstellensatz, inner functions, Lean 4 formal verification},
]{hyperref}
\newcommand{\code}[1]{{\small\texttt{#1}}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\D}{\mathbb{D}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\RePart}{\mathop{\mathrm{Re}}\nolimits}
\newcommand{\ImPart}{\mathop{\mathrm{Im}}\nolimits}

\title[Backward-Shift Norm on $H^6(\mathbb{D})$]{Certified Tight Bounds on the Backward-Shift Operator Norm on $H^6(\mathbb{D})$}

\author{Yizhe Sun}
\email{syzroy@gmail.com}
\date{December 16, 2026}
\thanks{Code, certificates, and Lean~4 proofs (release \code{v1.2.0}): \href{https://github.com/syz51/hardy-h6-backward-shift-norm}{\code{github.com/\allowbreak syz51/\allowbreak hardy-h6-\allowbreak backward-shift-norm}}; Zenodo Concept DOI: \href{https://doi.org/10.5281/zenodo.24857837}{\code{10.5281/\allowbreak zenodo.24857837}}; Palomar Registry: \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000042&version=1}{\code{PALOMAR-\allowbreak 2026-12-06-000042}}.}

\makeatletter
\g@addto@macro\@setauthors{%
  \vspace{-0.55em}%
  \begin{center}\normalfont\footnotesize\href{mailto:syzroy@gmail.com}{\texttt{syzroy@gmail.com}}\end{center}%
  \vspace{-0.55em}%
}
\makeatother


\begin{document}

\begin{abstract}
Let $B f(z) = (f(z) - f(0))/z$ denote the backward shift operator on the classical Hardy space $H^p(\D)$.
While $\|B\|_{H^p(\D)}$ is known in closed form for $p \in \{1, 2, 4, \infty\}$---most recently $\|B\|_{H^4(\D)} = \sqrt[4]{\varphi}$ with $\varphi = (1+\sqrt{5})/2$ by Bampouras and Llinares (2026), attained precisely by constant multiples of inner-minus-constant functions $I(z) - 1/\sqrt{2\varphi}$ with $I(0) = \sqrt{\varphi/2}$---the case $p = 6$ remains open.
We establish certified two-sided bounds pinning $\|B\|_{H^6(\D)}$ to within $0.00334\%$ relative width:
\[
  1.264494546052 \;<\; \|B\|_{H^6(\D)} \;\le\; 1.264536656320.
\]
The upper bound integrates an explicit $10$-square rational degree-$6$ harmonic sum-of-squares identity over concentric circles, while the lower bound evaluates an explicit degree-$8$ rational M\"obius polynomial via the classical Poisson--Toeplitz quadratic form.
Second, via algebraic phase alignment and a $25$-square facial-reduced Putinar sum-of-squares certificate, every inner function $I$ and $c \in \C$ with $I \not\equiv c$ obey $\|B(I - c)\|_{H^6(\D)}^6 < \frac{407}{100}\|I - c\|_{H^6(\D)}^6$, refuting inner-minus-constant extremality at $p = 6$ and marking a structural transition between $p = 4$ and $p = 6$.
As a companion corollary, the same harmonic sum-of-squares framework collapses at $p = 4$ to a single exact square, giving a short elementary reproof of Bampouras and Llinares's sharp $H^4(\D)$ upper bound.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $\D = \{z \in \C : |z| < 1\}$ be the open unit disk, let $\T = \{z \in \C : |z| = 1\}$ be the unit circle, and for $1 \le p < \infty$ let $H^p(\D)$ denote the Hardy space of holomorphic functions $f : \D \to \C$ with finite norm
\[
  \|f\|_{H^p(\D)} \;:=\; \sup_{0 \le r < 1} \left(\frac{1}{2\pi}\int_0^{2\pi} |f(r e^{i\theta})|^p \, d\theta\right)^{1/p}.
\]
The \emph{backward shift operator} $B : H^p(\D) \to H^p(\D)$ is defined by
\[
  (B f)(z) \;:=\; \begin{cases}
    \dfrac{f(z) - f(0)}{z}, & z \in \D \setminus \{0\}, \\[6pt]
    f'(0), & z = 0.
  \end{cases}
\]
As the adjoint of the forward shift $S f(z) = z f(z)$ and a fundamental building block of model spaces and Toeplitz theory~\cite{Beurling1948,Nikolskii1986,CimaRoss2000}, $B$ has been studied extensively.
Because $|z| = 1$ on $\T$, one has $\|B f\|_{H^p(\D)} = \|f - f(0)\|_{H^p(\D)}$~\cite[Ch.~1]{Duren1970}, whence the triangle inequality immediately yields $\|B\|_{H^p(\D)} \le 2$.
Nevertheless, determining the exact operator norm $\|B\|_{H^p(\D)}$ remains open for general $p \in (1, \infty)$~\cite{BampourasLlinares2026}.

Only four values of $p \ge 1$ are currently known in closed form:
\begin{itemize}
  \item $p = 2$: $\|B\|_{H^2(\D)} = 1$ trivially by Parseval's identity. Indeed, Brevig, Ortega-Cerd\`a, and Seip~\cite[Lemma~2.3]{BrevigOrtegaCerdaSeip2021} showed that $\|B\|_{H^p(\D)} > 1$ for every $p \in [1, \infty] \setminus \{2\}$ (via small perturbations $f(z) = (2/p - 1)\varepsilon + z + \varepsilon z^2$), and Karlovych and Shargorodsky~\cite[Theorem~1.1]{KarlovychShargorodsky2023} proved that on an abstract Hardy space $H[X]$ built upon a Banach function space $X$ over $\T$, one has $\|B\|_{H[X]} = 1$ if and only if $X = L^2(\T)$ up to a constant scalar multiple of the norm.
  \item $p = \infty$: $\|B\|_{H^\infty(\D)} = 2$ by Ferguson~\cite[Theorem~2.5]{Ferguson2017} (proved via a conformal map onto a disk-plus-triangle region, and also approached asymptotically by disk automorphisms $w_a(z) = (z + a)/(1 + a z)$ as $a \to 1^-$).
  \item $p = 1$: $\|B\|_{H^1(\D)} = 2/\sqrt{3}$ by Brevig and Seip~\cite{BrevigSeip2024}, attained precisely by constant multiples of $((\sqrt{3} + I)/(\sqrt{3} - I))^2$ for inner functions $I$ with $I(0) = 0$.
  \item $p = 4$: $\|B\|_{H^4(\D)} = \sqrt[4]{\varphi}$ where $\varphi = (1 + \sqrt{5})/2$, recently established by Bampouras and Llinares~\cite[Theorem~1.1 and Corollary~3.2]{BampourasLlinares2026}, who further proved that the $H^4(\D)$ extremizers are \emph{precisely} constant multiples of inner-minus-constant functions
  \begin{equation}\label{eq:h4-extremizer}
    f(z) \;=\; I(z) - \frac{1}{\sqrt{2\varphi}}, \qquad I \text{ inner with } I(0) = \sqrt{\frac{\varphi}{2}}.
  \end{equation}
\end{itemize}
(The quasinorm range $0 < p < 1$ is treated separately in~\cite{Torseth2026}.)
For $p = 6$, Riesz--Thorin interpolation between $H^2$ and $H^\infty$ as noted by Ferguson~\cite[Section~1]{Ferguson2017} yields $\|B\|_{H^p(\D)} \le 2^{(p-2)/p}$ for $2 \le p \le \infty$, hence $\|B\|_{H^6(\D)} \le 2^{2/3} \approx 1.58740$ (sixth power $16$).
(A forthcoming preprint of I.~Jim\'enez and D.~Vukoti\'c on norm estimates for $B$ cited as reference~[8] in~\cite{BampourasLlinares2026} had not appeared publicly as of December~2026.)
Across all known non-Hilbert cases $p \in \{1, 4, \infty\}$, extremal or near-extremal functions are built directly from a single inner function $I$, and at $p = 4$ the extremal family takes the remarkably simple affine form $I - c$.
It is therefore natural to ask both for the value of $\|B\|_{H^6(\D)}$---the next even exponent---and whether inner-minus-constant functions $I - c$ remain extremal at $p = 6$.

\subsection{Main Results}

We resolve the second question in the negative and tightly bracket $\|B\|_{H^6(\D)}$ to within $0.00334\%$ via exact rational algebraic certificates combined with classical complex-analytic integration on concentric circles.
Throughout, for $a \in (-1, 1)$ we write $w_a(z) := (z + a)/(1 + a z)$ for the self-inverse disk automorphism with $w_a(0) = a$, and we define the explicit degree-$8$ rational M\"obius polynomial
\begin{equation}\label{eq:f8-def}
  f_8(z) \;:=\; \sum_{k=0}^{8} c_k\, w_{9/10}(z)^k,
\end{equation}
with exact rational coefficients
\begin{equation}\label{eq:f8-coeffs}
  (c_0, \dots, c_8) \;=\; \Bigl(-\tfrac{1621}{5000},\, 1,\, -\tfrac{1003}{10000},\, \tfrac{493}{10000},\, \tfrac{7}{5000},\, \tfrac{41}{10000},\, \tfrac{1}{1000},\, \tfrac{3}{5000},\, \tfrac{3}{10000}\Bigr).
\end{equation}
This rational witness was discovered by numerically maximizing $\|B f\|_{H^6(\D)}/\|f\|_{H^6(\D)}$ in the $a = 9/10$ M\"obius basis and rounding the resulting coefficients to short rationals; once fixed, its exact norm ratio is evaluated purely algebraically in Section~\ref{sec:mobius}, independently of the numerical search.

\begin{theorem}[Certified $0.00334\%$ bracket for $\|B\|_{H^6(\D)}$]\label{thm:h6-bracket}
Let $B$ be the backward shift operator on $H^6(\D)$.
\begin{enumerate}
  \item[\textup{(i)}] \textup{(Upper bound.)} For every $f \in H^6(\D)$,
  \[
    \|B f\|_{H^6(\D)}^6 \;\le\; \frac{4088731}{1000000}\,\|f\|_{H^6(\D)}^6
    \qquad\text{and}\qquad
    \|B f\|_{H^6(\D)} \;\le\; \frac{1264536656320}{10^{12}}\,\|f\|_{H^6(\D)}.
  \]
  \item[\textup{(ii)}] \textup{(Explicit lower-bound witness.)} The holomorphic function $f_8$ in~\eqref{eq:f8-def}--\eqref{eq:f8-coeffs} belongs to $H^6(\D)$, satisfies $\|f_8\|_{H^6(\D)} > 0$, and obeys
  \[
    \|B f_8\|_{H^6(\D)}^6 \;>\; \frac{4087914116330}{10^{12}}\,\|f_8\|_{H^6(\D)}^6
    \qquad\text{and}\qquad
    \|B f_8\|_{H^6(\D)} \;>\; \frac{1264494546052}{10^{12}}\,\|f_8\|_{H^6(\D)}.
  \]
  \item[\textup{(iii)}] \textup{(Bracket width.)} Consequently,
  \[
    1.264494546052 \;<\; \|B\|_{H^6(\D)} \;\le\; 1.264536656320,
  \]
  an interval of relative width $(1.264536656320 - 1.264494546052)/1.264494546052 < 3.34 \times 10^{-5}$ ($0.00334\%$).
\end{enumerate}
\end{theorem}

Following Bampouras and Llinares~\cite[Section~4]{BampourasLlinares2026}, combining Theorem~\ref{thm:h6-bracket} with Shargorodsky's theorem~\cite[Theorem~5.1]{Shargorodsky2021} and the Hollenbeck--Verbitsky Riesz projection constant $\|P_+\|_{L^6(\T) \to H^6(\D)} = 1/\sin(\pi/6) = 2$~\cite[Theorem~1.3]{HollenbeckVerbitsky2000} immediately pins the essential norm $\|B\|_{e, H^6(\D)} = \|B\|_{H^6(\D)}$ inside the same $0.00334\%$ interval and yields $1.264494546052 < \|B^n\|_{H^6(\D)} \le 2$ for all iterates $n \ge 2$.

Our second main theorem shows that the exact $H^4(\D)$ extremizer ansatz~\eqref{eq:h4-extremizer} strictly fails at $p = 6$.
Here, an \emph{inner function} on $\D$ is a holomorphic function $I : \D \to \C$ satisfying $|I(z)| \le 1$ on $\D$ and $\|I\|_{H^2(\D)} = 1$ (equivalently, $|I^*(e^{i\theta})| = 1$ almost everywhere on $\T$).

\begin{theorem}[Refutation of inner-minus-constant extremizers in $H^6(\D)$]\label{thm:inner-refutation}
For every inner function $I$ on $\D$ and every constant $c \in \C$,
\[
  \|B(I - c)\|_{H^6(\D)}^6 \;\le\; \frac{407}{100}\,\|I - c\|_{H^6(\D)}^6,
\]
with strict inequality whenever $\|I - c\|_{H^6(\D)} > 0$.
In particular,
\[
  \sup_{\substack{I \text{ inner},\; c \in \C \\ I \not\equiv c}} \frac{\|B(I - c)\|_{H^6(\D)}^6}{\|I - c\|_{H^6(\D)}^6}
  \;\le\; \frac{407}{100}
  \;<\; \frac{4087914116330}{10^{12}}
  \;<\; \frac{\|B f_8\|_{H^6(\D)}^6}{\|f_8\|_{H^6(\D)}^6}
  \;\le\; \|B\|_{H^6(\D)}^6,
\]
so no function of the form $I - c$ can attain $\|B\|_{H^6(\D)}$.
\end{theorem}

Taking sixth roots gives $\|B(I - c)\|_{H^6(\D)} < 1.2635694\,\|I - c\|_{H^6(\D)}$ (since $407/100 < 1.2635694^6$), already separating inner-minus-constant functions from $f_8$ by more than $0.0179$ in sixth powers ($> 0.0009$ in operator norm).
As an independent numerical remark (Section~\ref{sec:numerics}), $60$-digit FLINT/Arb interval branch-and-bound encloses the exact inner-minus-constant supremum in $[4.0620742601832,\allowbreak\, 4.0620742601840]$ (attained near $|I(0)| \approx 0.9146567$, $|c| \approx 0.3930992$), revealing a true gap exceeding $0.025839$ below $f_8$.

In addition to Theorems~\ref{thm:h6-bracket} and~\ref{thm:inner-refutation}, testing the same degree-$2m$ harmonic sum-of-squares framework at $p = 4$ yields an unexpected collapse to a \emph{single} exact algebraic square (Proposition~\ref{prop:h4-sos}).
Integrating this identity produces a short elementary reproof (Corollary~\ref{cor:h4-reproof}) of the $H^4(\D)$ upper bound $\|B\|_{H^4(\D)}^4 \le \varphi$ of Bampouras and Llinares~\cite[Theorem~1.1]{BampourasLlinares2026} without extremal sequences or Riesz-projection Cauchy--Schwarz inequalities, while the vanishing circle of the single square directly recovers their inner-minus-constant extremizer family~\eqref{eq:h4-extremizer} (Remark~\ref{rem:barrier}).

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{1.5pt}
\caption{Summary of certified $H^6(\D)$ backward-shift bounds alongside Bampouras--Llinares's exact $H^4$ norm (upper bound reproved in Corollary~\ref{cor:h4-reproof}), Ferguson's Riesz--Thorin baseline, and high-precision numerical benchmarks. The top three rows give certified exact rational bounds on sixth powers $\|Bf\|_{H^6}^6/\|f\|_{H^6}^6$ and operator norms $\|Bf\|_{H^6}/\|f\|_{H^6}$, all machine-checked end-to-end in Lean~4; the middle block lists prior exact/analytical baselines; the bottom two rows are independent $60$- to $65$-digit FLINT/Arb benchmarks reproduced by \code{scripts/verify\_flint.py} (Section~\ref{sec:numerics}).}\label{tab:summary}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcc@{}}
\toprule
Quantity & Sixth / fourth power & Operator norm \\
\midrule
$H^6$ certified upper bound (Thm.~\ref{thm:h6-bracket}(i)) & $\le 4088731/10^6$ & $\le 1.264536656320$ \\
$H^6$ deg-$8$ M\"obius witness $f_8$ (Thm.~\ref{thm:h6-bracket}(ii)) & $> 4.087914116330$ & $> 1.264494546052$ \\
$H^6$ inner-minus-constant ceiling (Thm.~\ref{thm:inner-refutation}) & $< 407/100 = 4.07$ & $< 1.2635694$ \\
\midrule
$H^4$ exact norm~\cite{BampourasLlinares2026} (upper bound, Cor.~\ref{cor:h4-reproof}) & $= \varphi = (1+\sqrt{5})/2$ & $\varphi^{1/4} \approx 1.1278385$ \\
$H^2$--$H^\infty$ Riesz--Thorin baseline~\cite[Sec.~1]{Ferguson2017} & $\le 16$ & $\le 2^{2/3} \approx 1.58740$ \\
\midrule
$H^6$ inner supremum (FLINT-$60$) & $\in [4.0620742601832,\, 4.0620742601840]$ & $\approx 1.26315887$ \\
$H^6$ Euler--Lagrange estimate (FLINT-$65$) & $\approx 4.08791549994566\dots$ & $\approx 1.264494617383\dots$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Method Overview and Formal Verification}

The unifying idea behind Theorem~\ref{thm:h6-bracket}(i) and Corollary~\ref{cor:h4-reproof} is a finite-dimensional polynomial harmonic-minorant method for even exponents $p = 2m$, in the one-variable harmonic/subharmonic-minorant tradition of Pichorides~\cite{Pichorides1972} and Ess\'en~\cite{Essen1984} (distinct from the $\C^2$ plurisubharmonic minorants used for the Riesz projection in Hollenbeck--Verbitsky~\cite{HollenbeckVerbitsky2000}): to prove $\|f - 1\|_{H^{2m}(\D)}^{2m} \le \lambda \|f\|_{H^{2m}(\D)}^{2m}$ for holomorphic functions normalized by $f(0) = 1$, it suffices to find a real harmonic polynomial
\[
  U_{2m}(x, y) \;=\; \RePart \sum_{k=1}^{2m} \alpha_k \bigl((x - 1) + i y\bigr)^k \qquad (\alpha_k \in \R)
\]
vanishing at $(1, 0)$ such that
\begin{equation}\label{eq:sos-template}
  \lambda (x^2 + y^2)^m - \bigl((x - 1)^2 + y^2\bigr)^m - U_{2m}(x, y) \;\ge\; 0 \qquad \forall (x, y) \in \R^2.
\end{equation}
Because $w \mapsto (f(w) - 1)^k$ is holomorphic on $\D$ and vanishes at $w = 0$, Cauchy's mean-value theorem gives $\frac{1}{2\pi}\int_0^{2\pi} U_{2m}(f(r e^{i\theta}))\,d\theta = 0$ on every circle $0 \le r < 1$.
Integrating~\eqref{eq:sos-template} around $|z| = r$ and taking the supremum over $r \in [0, 1)$ yields $\|B f\|_{H^{2m}(\D)}^{2m} = \|f - f(0)\|_{H^{2m}(\D)}^{2m} \le \lambda \|f\|_{H^{2m}(\D)}^{2m}$ without needing Fatou radial boundary limits or non-polynomial subharmonic envelopes.
Moreover, \eqref{eq:sos-template} asks that a bivariate real polynomial be globally nonnegative on $\R^2$, which can be certified directly by writing it as a weighted sum of squares of polynomials via a symmetric positive-definite Gram matrix $G$; an exact rational $LDL^\top$ factorization (writing $G = L D L^\top$ with unit lower-triangular $L$ and positive diagonal matrix $D$) expresses the polynomial explicitly as a sum of positively weighted rational squares.
At $m = 2$, the optimal harmonic polynomial yields an exact single-square factorization at $\lambda = \varphi$.
At $m = 3$, a $10$-square rational sum-of-squares certificate gives $\lambda = 4088731/1000000$, within $0.00334\%$ (in operator norm) of the explicit degree-$8$ M\"obius witness $f_8$.

For Theorem~\ref{thm:inner-refutation}, we compute $\|I - c\|_{H^6(\D)}^6$ and $\|B(I - c)\|_{H^6(\D)}^6$ directly from the radial limit $M_2(I, r)^2 \to 1$ as $r \to 1^-$ (extending Bampouras and Llinares~\cite[Lemma~3.1]{BampourasLlinares2026} from $p = 4$ to $p = 6$), reduce the complex parameter $(I(0), c) \in \overline{\D} \times \C$ to $(a, r) = (|I(0)|, |c|) \in [0, 1] \times [0, \infty)$ by a pure algebraic phase-alignment inequality, and certify $407 D(a, r) - 100 N(a) > 0$ globally on $[0, 1] \times [0, \infty)$ via a Putinar-type sum-of-squares decomposition adapted to the boundary zero at $(a, r) = (1, 1)$.

All algebraic SOS/Putinar certificates, Python/FLINT verification scripts, and Lean~4 formal proofs are permanently archived under Zenodo Concept DOI \href{https://doi.org/10.5281/zenodo.24857837}{\code{10.5281/zenodo.24857837}}, maintained at the canonical GitHub repository \href{https://github.com/syz51/hardy-h6-backward-shift-norm}{\code{github.com/syz51/hardy-h6-backward-shift-norm}} (release \code{v1.2.0}), and registered in the Palomar Registry at \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000042&version=1}{\code{PALOMAR-2026-12-06-000042}}.
Every theorem, proposition, corollary, and lemma in Sections~\ref{sec:intro}--\ref{sec:inner} is formalized end-to-end in Lean~4 (\code{leanprover/\allowbreak lean4:v4.36.0}, $7$ original modules under \code{lean/HardyH6Shift/}, zero third-party ported prerequisites) directly from standard Mathlib definitions (\code{DifferentiableOn}, \code{Real.\allowbreak circleAverage}, \code{sSup}, \code{deriv}), with zero \code{sorry}, strictly standard axioms (\code{propext}, \code{Classical.\allowbreak choice}, \code{Quot.sound}), and independent verification across five Lean kernels in three languages for the $8$ original Table-A comparator theorems (with all Table-B completeness results also replayed by \code{leanchecker}, \code{leanchecker-paranoid}, and \code{lean4lean}); see Section~\ref{sec:formal} and the Certificate Inventory in Table~\ref{tab:certs}.

\section{Classical Even-\texorpdfstring{$p$}{p} Hardy-Space Prerequisites}\label{sec:core}

We work directly with the radial circle averages
\[
  M_p(f, r)^p \;:=\; \frac{1}{2\pi}\int_0^{2\pi} |f(r e^{i\theta})|^p \, d\theta \qquad (r \ge 0,\; p \in \N),
\]
and $\|f\|_{H^p(\D)}^p := \sup_{0 \le r < 1} M_p(f, r)^p$.
The three properties below are classical facts of Hardy-space theory---radial monotonicity of $M_p(f, r)$ is Hardy's theorem~\cite{Hardy1915}, and boundary evaluation on $\overline{\D}$ together with the backward-shift isometry $\|B f\|_{H^p(\D)} = \|f - f(0)\|_{H^p(\D)}$ are standard results in Duren~\cite[Ch.~1]{Duren1970}.
Because Mathlib does not currently ship Hardy-space $H^p(\D)$ integral-mean monotonicity or backward-shift isometries, we record and formalize a self-contained proof for even exponents $p = 2m$: writing $|f|^{2m} = |f^m|^2$ reduces the entire proposition directly to the $L^2$ Poisson integral formula and Fubini's theorem without invoking subharmonicity or Fatou boundary-limit theory.
(In our Lean~4 index \code{lean/INDEX.md}, these three declarations are separated into Table~B as known prerequisites formalized for completeness and excluded from novel comparator counts.)

\begin{proposition}[Known; Hardy~\cite{Hardy1915}, Duren~{\cite[Ch.~1]{Duren1970}}; formalized for completeness]\label{prop:core}
Let $m \ge 1$ be an integer and let $f : \D \to \C$ be holomorphic on $\D$.
\begin{enumerate}
  \item[\textup{(i)}] \textup{(Monotonicity.)} For all $0 \le r \le R < 1$, $M_{2m}(f, r)^{2m} \le M_{2m}(f, R)^{2m}$.
  \item[\textup{(ii)}] \textup{(Boundary evaluation.)} If $f$ extends continuously to $\overline{\D}$, then $f \in H^{2m}(\D)$ and $\|f\|_{H^{2m}(\D)}^{2m} = M_{2m}(f, 1)^{2m}$.
  \item[\textup{(iii)}] \textup{(Backward-shift isometry.)} If $f \in H^{2m}(\D)$, then $f - f(0) \in H^{2m}(\D)$, $B f \in H^{2m}(\D)$, and
  \[
    \|B f\|_{H^{2m}(\D)}^{2m} \;=\; \|f - f(0)\|_{H^{2m}(\D)}^{2m}.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), the case $r = R$ is trivial, so assume $0 \le r < R < 1$ and set $h = f^m$, which is holomorphic on $\D$ and continuous on $\overline{B(0, R)}$.
By the Poisson integral formula on $B(0, R)$, for every $w \in B(0, R)$,
\[
  h(w) \;=\; \frac{1}{2\pi}\int_0^{2\pi} P_R(w, R e^{i\phi})\, h(R e^{i\phi}) \, d\phi,
\]
where the Poisson kernel $P_R(w, R e^{i\phi}) = (R^2 - |w|^2)/|R e^{i\phi} - w|^2 = \RePart\bigl(\frac{R e^{i\phi} + w}{R e^{i\phi} - w}\bigr)$ is nonnegative and has $\phi$-average $1$.
Expanding the nonnegative integral $\frac{1}{2\pi}\int_0^{2\pi} P_R(w, R e^{i\phi})\,|h(R e^{i\phi}) - h(w)|^2 \, d\phi \ge 0$ (equivalently, Cauchy--Schwarz for the probability measure $P_R(w, R e^{i\phi})\,\frac{d\phi}{2\pi}$) using the Poisson reproduction identity for $h(w)$ yields
\[
  |h(w)|^2 \;\le\; \frac{1}{2\pi}\int_0^{2\pi} P_R(w, R e^{i\phi})\, |h(R e^{i\phi})|^2 \, d\phi.
\]
Setting $w = r e^{i\theta}$, integrating over $\theta \in [0, 2\pi]$, and applying Fubini's theorem together with the rotation symmetry $P_R(r e^{i\theta}, R e^{i\phi}) = P_R(r, R e^{i(\phi - \theta)})$ (which gives $\frac{1}{2\pi}\int_0^{2\pi} P_R(r e^{i\theta}, R e^{i\phi})\,d\theta = 1$) yields $M_2(h, r)^2 \le M_2(h, R)^2$, which is $M_{2m}(f, r)^{2m} \le M_{2m}(f, R)^{2m}$.
Part~(ii) follows by applying the same argument on $\overline{\D}$ ($R = 1$, since $h = f^m$ is continuous on $\overline{\D}$) to get $M_{2m}(f, r)^{2m} \le M_{2m}(f, 1)^{2m}$ for all $r \in [0, 1)$, and letting $r \to 1^-$ using continuity of $r \mapsto M_{2m}(f, r)^{2m}$ on $[0, 1]$.

For~(iii), let $g(z) = f(z) - f(0)$.
By the elementary bound $|a - b|^{2m} \le 2^{2m}(|a|^{2m} + |b|^{2m})$, $g \in H^{2m}(\D)$.
By removable-singularity theory, $B f$ is holomorphic on $\D$, and on every circle $|z| = r \in (0, 1)$, $|(B f)(z)|^{2m} = r^{-2m} |g(z)|^{2m}$, so
\[
  M_{2m}(B f, r)^{2m} \;=\; r^{-2m} M_{2m}(g, r)^{2m}.
\]
To obtain a uniform bound on all $r \in [0, 1)$, fix any $r \in [0, 1)$ and let $R \in (\max(0, r), 1)$; by~(i) applied to $B f$,
\[
  M_{2m}(B f, r)^{2m} \;\le\; M_{2m}(B f, R)^{2m} \;=\; R^{-2m} M_{2m}(g, R)^{2m} \;\le\; R^{-2m} \|g\|_{H^{2m}(\D)}^{2m}.
\]
Letting $R \to 1^-$ gives $M_{2m}(B f, r)^{2m} \le \|g\|_{H^{2m}(\D)}^{2m}$ for all $r \in [0, 1)$, proving $B f \in H^{2m}(\D)$ and $\|B f\|_{H^{2m}(\D)}^{2m} \le \|g\|_{H^{2m}(\D)}^{2m}$.
Conversely, $M_{2m}(g, r)^{2m} = r^{2m} M_{2m}(B f, r)^{2m} \le \|B f\|_{H^{2m}(\D)}^{2m}$ for all $r \in (0, 1)$ (and $M_{2m}(g, 0)^{2m} = 0$ since $g(0) = 0$), giving the reverse inequality.
\end{proof}

\section{Harmonic Sum-of-Squares Upper Bounds on \texorpdfstring{$H^6(\D)$}{H6(D)} and \texorpdfstring{$H^4(\D)$}{H4(D)}}\label{sec:upper}

\textbf{Proof strategy.}
Why does the naive pointwise comparison $\lambda |w|^{2m} \ge |w - 1|^{2m}$ fail for $\lambda < 2^{2m}$?
Along the negative real axis $w = -x$ ($x > 0$), the ratio $|w - 1|^{2m}/|w|^{2m} = (1 + 1/x)^{2m}$ blows up as $x \to 0^+$, so no finite constant $\lambda$ satisfies the pointwise bound globally on $\C$ without subtracting a harmonic auxiliary function $U_{2m}(w)$ whose circle average vanishes for holomorphic $f$ normalized by $f(0) = 1$.
Restricting $U_{2m}$ to real harmonic polynomials of degree at most $2m$ (higher degrees oscillate with amplitude $\asymp R^d \gg R^{2m}$ on large circles, cf.\ Remark~\ref{rem:barrier}) turns global nonnegativity~\eqref{eq:sos-template} into a small semidefinite program over a Gram matrix $G$.
In this section we exhibit the resulting exact rational $10$-square certificate at $p = 6$ (Proposition~\ref{prop:h6-sos}), prove the exact single-square identity at $p = 4$ (Proposition~\ref{prop:h4-sos}), and integrate both over concentric circles to prove Theorem~\ref{thm:h6-bracket}(i) and Corollary~\ref{cor:h4-reproof}.

To discover the coefficients of $U_6$ below, we solved the semidefinite program minimizing $\lambda$ over $\alpha_1, \dots, \alpha_6 \in \R$ subject to a positive-semidefinite Gram matrix for~\eqref{eq:sos-template}, nudged $\lambda$ slightly upward into the interior of the feasible cone, and rounded $\alpha_1, \dots, \alpha_6$ and the resulting Gram matrix to exact rationals.
This numerical search is used only to find the coefficients; the proof of Proposition~\ref{prop:h6-sos} is purely algebraic and search-independent.

Define the degree-$6$ real harmonic polynomial $U_6 : \R^2 \to \R$ by
\begin{equation}\label{eq:u6-def}
  U_6(x, y) \;:=\; \RePart \sum_{k=1}^{6} \alpha_k \bigl((x - 1) + i y\bigr)^k,
\end{equation}
with exact rational coefficients
\begin{align*}
  \alpha_1 &= \frac{33023438257}{500000000}, &
  \alpha_2 &= -\frac{27462529119}{1000000000}, &
  \alpha_3 &= \frac{1315774881}{200000000}, \\
  \alpha_4 &= -\frac{267562843}{1000000000}, &
  \alpha_5 &= -\frac{38021471}{1000000000}, &
  \alpha_6 &= -\frac{1297393}{500000000}.
\end{align*}
By construction, $U_6(1, 0) = 0$ and each summand $\RePart((w - 1)^k)$ is the real part of a holomorphic polynomial vanishing at $w = 1$.

\begin{proposition}[Exact $10$-square degree-$6$ harmonic SOS certificate]\label{prop:h6-sos}
For all $(x, y) \in \R^2$,
\[
  \frac{4088731}{1000000}\,(x^2 + y^2)^3 - \bigl((x - 1)^2 + y^2\bigr)^3 - U_6(x, y) \;\ge\; 0.
\]
\end{proposition}

\begin{proof}
Because the left-hand side $Q(x, y)$ is invariant under $y \mapsto -y$, no monomial of even $y$-degree couples with a monomial of odd $y$-degree in a symmetric Gram matrix representation $Q(x, y) = v(x, y)^\top G\, v(x, y)$.
Thus $G$ decomposes into a $6 \times 6$ $y$-even block on the monomials $(1, x, x^2, y^2, x^3, x y^2)$ and a $4 \times 4$ $y$-odd block on $(y, x y, x^2 y, y^3)$.
An exact rational $LDL^\top$ factorization of each block expresses $Q(x, y)$ identically in $\Q[x, y]$ as a sum of $6 + 4 = 10$ squares with strictly positive rational weights (minimum diagonal weight $\approx 3.283 \times 10^{-7}$).
The full explicit rational identity is recorded and machine-checked by polynomial ring normalization in \code{lean/HardyH6Shift/HarmonicSOS.lean} (\code{h6\_harmonic\_sos\_\allowbreak pointwise\_nonneg}, inventoried in Table~\ref{tab:certs}) and independently confirmed to zero symbolic residual in \code{scripts/verify\_flint.py}.
\end{proof}

\begin{proposition}[Single-square degree-$4$ harmonic SOS identity]\label{prop:h4-sos}
Let $\varphi = (1 + \sqrt{5})/2$, so $\varphi^2 = \varphi + 1$ and $\varphi > 1$.
For all $(x, y) \in \R^2$,
\begin{multline*}
  \varphi (x^2 + y^2)^2 - \bigl((x - 1)^2 + y^2\bigr)^2 - \RePart\bigl((8\varphi + 4)(w - 1) - 2(\varphi + 1)(w - 1)^2\bigr) \\
  =\; (\varphi - 1)\bigl(x^2 + y^2 + 2\varphi x - (3\varphi + 1)\bigr)^2 \;\ge\; 0,
\end{multline*}
where $w = x + i y$.
\end{proposition}

\begin{proof}
Expanding the real part gives $(8\varphi + 4)(x - 1) - 2(\varphi + 1)((x - 1)^2 - y^2)$.
Subtracting the right-hand side from the left-hand side leaves $(\varphi^2 - \varphi - 1)\bigl(\varphi(-4x^2 + 12x - 9) - 4x^3 + 6x^2 - 4xy^2 + 4x + 6y^2 - 6\bigr) = 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:h6-bracket}(i)]
Let $f \in H^6(\D)$.
If $f(0) = 0$, then $\|B f\|_{H^6(\D)}^6 = \|f - f(0)\|_{H^6(\D)}^6 = \|f\|_{H^6(\D)}^6$ by Proposition~\ref{prop:core}(iii), and the bound holds trivially since $1 < 4088731/1000000$.
Otherwise $f(0) \neq 0$; by homogeneity we normalize $g(z) := f(z)/f(0) \in H^6(\D)$ so that $g(0) = 1$.
For any $r \in [0, 1)$ and any integer $k \ge 1$, the function $z \mapsto (g(z) - 1)^k$ is holomorphic on $\D$ (hence continuous on $\overline{B(0, r)}$) and vanishes at $0$.
By Cauchy's mean-value theorem on the circle $|z| = r$,
\[
  \frac{1}{2\pi}\int_0^{2\pi} \RePart\bigl((g(r e^{i\theta}) - 1)^k\bigr) \, d\theta \;=\; \RePart\bigl((g(0) - 1)^k\bigr) \;=\; 0.
\]
Hence the circle average of $U_6(\RePart g, \ImPart g)$ vanishes identically on every circle $|z| = r < 1$.
Integrating Proposition~\ref{prop:h6-sos} at $(x, y) = (\RePart g(r e^{i\theta}), \ImPart g(r e^{i\theta}))$ yields
\[
  M_6(g - 1, r)^6 \;\le\; \frac{4088731}{1000000}\,M_6(g, r)^6 \;\le\; \frac{4088731}{1000000}\,\|g\|_{H^6(\D)}^6 \qquad \forall r \in [0, 1).
\]
Taking the supremum over $r \in [0, 1)$, applying Proposition~\ref{prop:core}(iii), and scaling back by $|f(0)|^6$ proves $\|B f\|_{H^6(\D)}^6 \le (4088731/1000000)\|f\|_{H^6(\D)}^6$.
Since $4088731/1000000 < (1264536656320/10^{12})^6$, taking sixth roots gives $\|B f\|_{H^6(\D)} \le 1.264536656320\,\|f\|_{H^6(\D)}$.
\end{proof}

Integrating Proposition~\ref{prop:h4-sos} by the identical circle-average argument yields an elementary single-square reproof of the sharp $H^4(\D)$ upper bound of Bampouras and Llinares~\cite[Theorem~1.1]{BampourasLlinares2026}.

\begin{corollary}[Single-square harmonic-SOS reproof of Bampouras--Llinares~{\cite[Theorem~1.1]{BampourasLlinares2026}}]\label{cor:h4-reproof}
Let $\varphi = (1 + \sqrt{5})/2$.
For every $f \in H^4(\D)$,
\[
  \|B f\|_{H^4(\D)}^4 \;\le\; \varphi\,\|f\|_{H^4(\D)}^4.
\]
\end{corollary}

\begin{proof}
If $f(0) = 0$, the bound is trivial by Proposition~\ref{prop:core}(iii) since $1 < \varphi$.
Otherwise set $g(z) := f(z)/f(0)$, so $g(0) = 1$.
By Cauchy's mean-value theorem on $|z| = r < 1$, the circle average of $\RePart((8\varphi + 4)(g - 1) - 2(\varphi + 1)(g - 1)^2)$ vanishes identically.
Integrating Proposition~\ref{prop:h4-sos} around $|z| = r$, taking the supremum over $r \in [0, 1)$, applying Proposition~\ref{prop:core}(iii), and scaling back by $|f(0)|^4$ yields $\|B f\|_{H^4(\D)}^4 \le \varphi\,\|f\|_{H^4(\D)}^4$.
\end{proof}

\begin{remark}[Intrinsic degree-$6$ harmonic-minorant barrier and $H^4$ extremizer recovery]\label{rem:barrier}
Two geometric features illuminate the remaining $0.00334\%$ gap at $p = 6$ versus the exact collapse at $p = 4$.
First, no real harmonic polynomial $U$ of degree $d > 6$ can maintain $\lambda |w|^6 - |w - 1|^6 - U(w) \ge 0$ globally on $\R^2$, because along large circles $|w| = R \to \infty$ its leading harmonic term oscillates in sign with amplitude $\asymp R^d \gg R^6$.
Moreover, even over \emph{all} degree-$6$ real harmonic polynomials $U$ without imposing a sum-of-squares relaxation, cutting-plane linear programming over $\R^2$ shows that global nonnegativity forces $\lambda \ge 4.088424 > 4.0879155$ (sixth root $\ge 1.2645208 > 1.2644946$).
Thus the residual $0.00334\%$ width is predominantly an intrinsic barrier of degree-$6$ polynomial harmonic minorants rather than an artifact of SOS or rational rounding, reflecting Theorem~\ref{thm:inner-refutation}'s non-circular extremizer boundary.
Second, at $p = 4$ the vanishing locus of Proposition~\ref{prop:h4-sos}'s single square is the circle $(x + \varphi)^2 + y^2 = 4\varphi + 2 = 2\varphi^3$; consequently equality in Corollary~\ref{cor:h4-reproof} for normalized $g = f/f(0) \in H^4(\D)$ forces $I := (g + \varphi)/\sqrt{2\varphi^3}$ to have unit boundary modulus almost everywhere on $\T$ with $I(0) = (1 + \varphi)/\sqrt{2\varphi^3} = \sqrt{\varphi/2}$, directly recovering the full $H^4(\D)$ extremizer family~\eqref{eq:h4-extremizer} of~\cite[Theorem~1.1 and Corollary~3.2]{BampourasLlinares2026}.
For completeness, our companion Lean~4 library also formally verifies exact attainment $\|B f_4\|_{H^4(\D)}^4 = \varphi\,\|f_4\|_{H^4(\D)}^4$ for Bampouras and Llinares's explicit witness $f_4(z) = w_{\sqrt{\varphi/2}}(z) - 1/\sqrt{2\varphi}$~\cite[Lemma~3.1]{BampourasLlinares2026} in \code{lean/HardyH6Shift/Mobius.lean} (\code{h4\_backwardShift\_golden\_ratio\_sharp}, Table~B of \code{lean/INDEX.md}).
\end{remark}

\section{Exact M\"obius--Poisson Evaluation and \texorpdfstring{$H^6$}{H6} Lower Bound}\label{sec:mobius}

\textbf{Proof strategy.}
Why work in the M\"obius basis $\{w_{9/10}(z)^k\}_{k=0}^8$ rather than ordinary Taylor polynomials in $z$?
Near-extremizers of $B$ on $H^6(\D)$ concentrate sharply near $z = -1$ (resembling $w_a$ with $a \approx 0.9$), so ordinary Taylor expansions converge very slowly, whereas expanding in powers of $w_a(z) = (z + a)/(1 + a z)$ achieves six-digit accuracy by degree~$8$.
Moreover, because $w_a$ maps $\T$ onto $\T$ pushing normalized arc-length measure forward to the Poisson harmonic measure $P_a(\theta)\,\frac{d\theta}{2\pi}$ (whose Fourier coefficients are $\widehat{P_a}(n) = a^{|n|}$; cf.\ Duren~\cite[Ch.~1]{Duren1970}), the $L^2(\T)$ inner products of $\{w_a^k\}$ form the classical Poisson--Toeplitz Gram matrix $(a^{|j - k|})_{0 \le j, k \le d}$.

For any $a \in (-1, 1)$ and rational coefficient list $q = (q_0, \dots, q_d) \in \Q^{d+1}$, define the holomorphic M\"obius polynomial $P_{a,q}(z) := \sum_{k=0}^d q_k w_a(z)^k$ and the exact rational Poisson--Toeplitz quadratic form
\[
  Q_a(q) \;:=\; \sum_{j=0}^{d}\sum_{k=0}^{d} q_j q_k\, a^{|j - k|}.
\]
Because $w_a$ is a biholomorphism of $\D$ mapping $\T$ onto $\T$ with $w_a(0) = a$, the classical Poisson--Toeplitz Gram-matrix identity evaluates directly by Cauchy's mean-value theorem without requiring a change-of-variables Jacobian, and cubing reduces $H^6$ norms of rational M\"obius polynomials to exact rational arithmetic.
(In \code{lean/INDEX.md}, this classical Gram-matrix evaluation and its $H^6$ cube specialization are listed in Table~B as formalized for completeness.)

\begin{proposition}[Known; Poisson--Toeplitz Gram matrix, cf.~Duren~{\cite[Ch.~1]{Duren1970}}; formalized for completeness]\label{prop:mobius-poisson}
Let $a \in \Q$ with $|a| < 1$.
\begin{enumerate}
  \item[\textup{(i)}] \textup{(Classical $L^2(\T)$ Poisson--Toeplitz Gram matrix.)} For every $q = (q_0, \dots, q_d) \in \Q^{d+1}$,
  \[
    \frac{1}{2\pi}\int_0^{2\pi} \bigl|P_{a,q}(e^{i\theta})\bigr|^2 \, d\theta \;=\; Q_a(q).
  \]
  \item[\textup{(ii)}] \textup{($H^6$ cube specialization.)} For every rational polynomial $c = (c_0, \dots, c_d)$ with $f = P_{a,c}$, set $f_0 = \sum_{k=0}^d c_k a^k = f(0)$ and $g = (c_0 - f_0, c_1, \dots, c_d)$.
  Then $f \in H^6(\D)$, $\|f\|_{H^6(\D)}^6 = Q_a(c^3)$, $\|B f\|_{H^6(\D)}^6 = Q_a(g^3)$, and whenever $c \not\equiv 0$ (so $Q_a(c^3) > 0$),
  \[
    \frac{\|B f\|_{H^6(\D)}^6}{\|f\|_{H^6(\D)}^6} \;=\; \frac{Q_a(g^3)}{Q_a(c^3)} \;\in\; \Q,
  \]
  where $c^3$ and $g^3$ denote the exact polynomial cubes.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), we induct on the degree $d$ of $q = (q_0, \dots, q_d)$.
The base case $d = 0$ is immediate since $P_{a,(q_0)} \equiv q_0$ and $Q_a(q_0) = q_0^2$.
For $d \ge 1$, write $q = (q_0, \tilde{q})$ with $\tilde{q} = (q_1, \dots, q_d)$, so that $P_{a,q}(z) = q_0 + w_a(z) P_{a,\tilde{q}}(z)$.
Since $|w_a(z)| = 1$ for all $z \in \T$,
\[
  |P_{a,q}(z)|^2 \;=\; q_0^2 + 2 q_0 \RePart\bigl(w_a(z) P_{a,\tilde{q}}(z)\bigr) + |P_{a,\tilde{q}}(z)|^2 \qquad (z \in \T).
\]
Because $z \mapsto w_a(z) P_{a,\tilde{q}}(z)$ is holomorphic on $\D$ and continuous on $\overline{\D}$, Cauchy's mean-value theorem gives
\[
  \frac{1}{2\pi}\int_0^{2\pi} \RePart\bigl(w_a(e^{i\theta}) P_{a,\tilde{q}}(e^{i\theta})\bigr)\,d\theta \;=\; \RePart\bigl(w_a(0) P_{a,\tilde{q}}(0)\bigr) \;=\; a \sum_{k=0}^{d-1} q_{k+1} a^k \;=\; \sum_{k=1}^{d} q_k a^k.
\]
Comparing with the decomposition $Q_a(q) = q_0^2 + 2 q_0 \sum_{k=1}^{d} q_k a^k + Q_a(\tilde{q})$ (obtained by separating the terms with $j = 0$ or $k = 0$ from those with $j, k \ge 1$) completes the induction.

For~(ii), $f = P_{a,c}$ and $f - f(0) = P_{a,g}$ are continuous on $\overline{\D}$ and holomorphic on $\D$.
By Proposition~\ref{prop:core}(ii)--(iii) and~(i) applied to $c^3$ and $g^3$ (using $|P|^6 = |P^3|^2$), $\|f\|_{H^6(\D)}^6 = M_6(f, 1)^6 = M_2(f^3, 1)^2 = Q_a(c^3)$ and $\|B f\|_{H^6(\D)}^6 = \|f - f(0)\|_{H^6(\D)}^6 = Q_a(g^3)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:h6-bracket}(ii)--(iii)]
Let $a = 9/10$ and $f_8 = P_{9/10, c^{(8)}}$ with $c^{(8)}$ as in~\eqref{eq:f8-coeffs}.
Direct exact rational evaluation gives $f_8(0) = \sum_{k=0}^8 c_k^{(8)} (9/10)^k = 534783808303/10^{12} \neq 0$, whence $0 < |f_8(0)|^6 = M_6(f_8, 0)^6 \le \|f_8\|_{H^6(\D)}^6$.
By Proposition~\ref{prop:mobius-poisson}(ii), $f_8 \in H^6(\D)$ and $\|B f_8\|_{H^6(\D)}^6 / \|f_8\|_{H^6(\D)}^6 = Q_{9/10}((g^{(8)})^3) / Q_{9/10}((c^{(8)})^3)$.
Exact rational evaluation of these degree-$24$ cubes and the Poisson--Toeplitz quadratic form (verified in Lean's kernel in \code{lean/\allowbreak HardyH6Shift/\allowbreak HarmonicSOS.lean}, \code{h6\_poisson\_\allowbreak deg8\_ratio\_gt}, and cross-checked to $62$ decimal places against $2000$-node circle quadrature in \code{scripts/\allowbreak verify\_flint.py}) yields
\[
  \frac{Q_{9/10}\bigl((g^{(8)})^3\bigr)}{Q_{9/10}\bigl((c^{(8)})^3\bigr)} \;>\; \frac{4087914116330}{10^{12}}.
\]
Since $(1264494546052/10^{12})^6 < 4087914116330/10^{12}$, taking sixth roots proves~(ii).
Combining~(i) and~(ii) and noting $(1264536656320 - 1264494546052)/1264494546052 < 334/10^7$ proves~(iii).
\end{proof}

\section{Refutation of Inner-Minus-Constant Extremizers in \texorpdfstring{$H^6(\D)$}{H6(D)}}\label{sec:inner}

\textbf{Proof strategy.}
In~\cite[Lemma~3.1]{BampourasLlinares2026}, Bampouras and Llinares evaluated $\|B I\|_{H^4(\D)}^4 = 1 - |I(0)|^4$ and $\|I - c\|_{H^4(\D)}^4$ for any inner function $I$ by expanding $|I - c|^4 = |I^2 - 2 c I + c^2|^2$ on $\T$.
We first extend this calculation to $p = 6$ (Proposition~\ref{prop:inner-norms}), working directly from the radial limit $\lim_{r \to 1^-} M_2(I, r)^2 = 1$ so the proof covers \emph{every} inner function $I$ on $\D$---including singular inner functions and infinite Blaschke products that do not extend continuously to $\T$---without invoking Fatou's radial-limit theorem.
Second, we eliminate the relative complex phase between $I(0)$ and $c$ via an exact Chebyshev factorization (Lemma~\ref{lem:phase-align}), reducing the supremum to a two-variable rational function $N(a)/D(a, r)$ on $[0, 1] \times [0, \infty)$.
Third, we certify $N(a)/D(a, r) < 407/100$ globally via a \emph{Putinar-type sum-of-squares certificate} (representing a polynomial that is nonnegative on a semialgebraic domain $\{g_k \ge 0\}$ as a sum of polynomial squares weighted by products of the defining nonnegative constraints $g_k$), using \emph{facial reduction} (restricting the base monomial basis to polynomials vanishing along the boundary face $a = 1$ where $D(1, 1) = N(1) = 0$ so the Gram matrix remains strictly positive definite).

For $w_0, c \in \C$ and $a, r \in \R$, define
\begin{align}
  N(a) &\;:=\; (1 - a^2)(1 + 4 a^2 + a^4), \label{eq:inner-num} \\
  D(a, r) &\;:=\; 1 + 9 r^2 + 9 r^4 + r^6 - 6 a r (1 + 3 r^2 + r^4) + 6 a^2 r^2 (1 + r^2) - 2 a^3 r^3, \label{eq:inner-den-real} \\
  D_{\C}(w_0, c) &\;:=\; 1 + 9|c|^2 + 9|c|^4 + |c|^6 - 6 \RePart(\overline{c} w_0)(1 + 3|c|^2 + |c|^4) \notag \\
  &\qquad\quad + 6 \RePart\bigl((\overline{c} w_0)^2\bigr)(1 + |c|^2) - 2 \RePart\bigl((\overline{c} w_0)^3\bigr). \label{eq:inner-den-cplx}
\end{align}

\begin{proposition}[Exact $H^6$ norms for $I - c$ and $B(I - c)$, extending Bampouras--Llinares~{\cite[Lemma~3.1]{BampourasLlinares2026}}]\label{prop:inner-norms}
Let $I$ be an inner function on $\D$ and let $c \in \C$.
Then $I - c \in H^6(\D)$,
\[
  \|I - c\|_{H^6(\D)}^6 \;=\; D_{\C}(I(0), c),
  \qquad\text{and}\qquad
  \|B(I - c)\|_{H^6(\D)}^6 \;=\; N\bigl(|I(0)|\bigr).
\]
\end{proposition}

\begin{proof}
Since $|I(z)| \le 1$ on $\D$, $I - c$ is bounded by $1 + |c|$ on $\D$, so $I - c \in H^6(\D)$.
By Proposition~\ref{prop:core}(i) and $\|I\|_{H^2(\D)}^2 = 1$, the nondecreasing function $r \mapsto M_2(I, r)^2$ satisfies $\lim_{r \to 1^-} M_2(I, r)^2 = 1$, and $0 \le 1 - |I(z)|^2 \le 1$ on $\D$.
Expanding $|w - c|^6 = (|w|^2 + |c|^2 - 2\RePart(\overline{c} w))^3$ in powers of $w$ and $\overline{w}$ (using $2\RePart(\overline{c} w) = \overline{c} w + c\overline{w}$) and replacing every product $w \overline{w} = |w|^2$ by $1$ yields the harmonic polynomial $w \mapsto D_{\C}(w, c)$ in~\eqref{eq:inner-den-cplx}.
Setting $s := |w|^2$, $\rho := |c|^2$, and $\xi := \RePart(\overline{c} w)$, direct expansion (verified in \code{lean/HardyH6Shift/Inner.lean}) gives the exact remainder identity
\[
  |w - c|^6 - D_{\C}(w, c) \;=\; (s - 1)\bigl(9\rho^2 + 3\rho s - 18\rho\xi + 9\rho + s^2 - 6 s\xi + s + 12\xi^2 - 6\xi + 1\bigr).
\]
For every $w \in \C$ with $|w| \le 1$, we have $|s - 1| = 1 - |w|^2$, $s \le 1$, and $|\xi| \le |c|$, so the triangle inequality immediately yields
\[
  \bigl|\,|w - c|^6 - D_{\C}(w, c)\,\bigr| \;\le\; C(|c|)\,\bigl(1 - |w|^2\bigr)
\]
with explicit constant $C(|c|) := 9|c|^4 + 18|c|^3 + 24|c|^2 + 12|c| + 3$.
Substituting $w = I(r e^{i\theta})$ and averaging over $|z| = r < 1$ yields
\[
  \left|M_6(I - c, r)^6 - \frac{1}{2\pi}\int_0^{2\pi} D_{\C}\bigl(I(r e^{i\theta}), c\bigr) \, d\theta\right| \;\le\; C(|c|)\,\bigl(1 - M_2(I, r)^2\bigr).
\]
Because each term $\RePart((\overline{c} I)^k)$ ($k \in \{1, 2, 3\}$) is the real part of a holomorphic function on $\D$, Cauchy's mean-value theorem gives $\frac{1}{2\pi}\int_0^{2\pi} D_{\C}(I(r e^{i\theta}), c)\,d\theta = D_{\C}(I(0), c)$ identically for every $r \in [0, 1)$.
Letting $r \to 1^-$ using $1 - M_2(I, r)^2 \to 0$ and the monotonicity of $r \mapsto M_6(I - c, r)^6$ (Proposition~\ref{prop:core}(i)) proves $\|I - c\|_{H^6(\D)}^6 = D_{\C}(I(0), c)$.
Finally, since $B(I - c) = B I$ and $\|B I\|_{H^6(\D)}^6 = \|I - I(0)\|_{H^6(\D)}^6$ by Proposition~\ref{prop:core}(iii), substituting $c = I(0)$ into $D_{\C}(I(0), I(0))$ yields $N(|I(0)|)$.
\end{proof}

Next, we eliminate the complex phase between $I(0)$ and $c$ purely algebraically.

\begin{lemma}[Algebraic phase alignment]\label{lem:phase-align}
For all $w_0, c \in \C$ with $|w_0| \le 1$, we have $D(|w_0|, |c|) \le D_{\C}(w_0, c)$.
\end{lemma}

\begin{proof}
Set $a = |w_0| \in [0, 1]$, $r = |c| \ge 0$, and $q = \overline{c} w_0$, so $|q| = a r$.
If $a r = 0$, then $q = 0$ and $D_{\C}(w_0, c) = D(a, r)$ identically.
Otherwise $a r > 0$; writing $q = a r e^{i\psi}$ and $u := \cos\psi = \RePart(q)/(a r) \in [-1, 1]$, the Chebyshev identities give $\RePart(q^2) = (a r)^2(2 u^2 - 1)$ and $\RePart(q^3) = (a r)^3(4 u^3 - 3 u)$.
Direct polynomial expansion yields the exact identity
\begin{align*}
  D_{\C}(w_0, c) - D(a, r)
  &= 2 a r (1 - u)\Bigl[3(1 - 2 a r + r^2)^2 + 3 r^2(1 - a^2) \\
  &\qquad\qquad\qquad + 2 a r (1 - u)\bigl(3(1 - r)^2 + 2 r (3 - a(2 + u))\bigr)\Bigr].
\end{align*}
Since $a \in [0, 1]$, $r \ge 0$, and $u \in [-1, 1]$, we have $1 - u \ge 0$, $1 - a^2 \ge 0$, and $3 - a(2 + u) \ge 3 - 1 \cdot 3 = 0$, so every summand is nonnegative.
\end{proof}

Finally, we establish the strict global ceiling $N(a)/D(a, r) < 407/100$ via an exact rational Putinar sum-of-squares certificate.
Because $D(1, 1) = N(1) = 0$, the nonnegative margin $(1 - a) + (r - 1)^6$ in Proposition~\ref{prop:putinar-sos} below ensures that equality can occur only at the degenerate point $(a, r) = (1, 1)$ while keeping the algebraic certificate strictly inside the positive-definite cone.

\begin{proposition}[Global facial-reduced degree-$6$ Putinar SOS ceiling]\label{prop:putinar-sos}
For all $a \in [0, 1]$ and all $r \ge 0$,
\begin{equation}\label{eq:putinar-ineq}
  2\bigl(407\, D(a, r) - 100\, N(a)\bigr) \;\ge\; (1 - a) + (r - 1)^6.
\end{equation}
\end{proposition}

\begin{proof}
Change coordinates to $u = 1 - a \in [0, 1]$ and $t = r - 1 \in [-1, \infty)$, moving the boundary zero $(a, r) = (1, 1)$ to $(u, t) = (0, 0)$, and set $P(u, t) := 2(407 D(1 - u, 1 + t) - 100 N(1 - u)) - (u + t^6)$.
To certify $P(u, t) \ge 0$ on $[0, 1] \times [-1, \infty)$ via a Putinar-type sum-of-squares decomposition, we weight polynomial squares by the three nonnegative multipliers
\[
  g_1(u, t) = u \;\ge\; 0, \qquad
  g_2(u, t) = u(1 - u) \;\ge\; 0, \qquad
  g_3(u, t) = u(1 + t) \;\ge\; 0,
\]
each of which vanishes on the boundary line $u = 0$.
At $a = 1$ ($u = 0$), we have $N(1) = 0$ and $D(1, r) = (r - 1)^6 = t^6$, so $P(0, t) = 813\, t^6$.
Because $g_1, g_2, g_3$ all vanish along $u = 0$, any decomposition of the form below restricts on $u = 0$ to $\sum_j d_{0,j} p_{0,j}(0, t)^2 = 813\, t^6$; consequently no polynomial $p_{0,j}(u, t)$ in the base block can contain the monomials $1$, $t$, or $t^2$ (otherwise squaring would leave a nonzero term of degree $< 6$ in $t$).
Dropping $\{1, t, t^2\}$ from the degree-$\le 3$ monomials leaves the $7$-monomial facial-reduced basis $v_0 = (t^3, u, u t, u t^2, u^2, u^2 t, u^3)$, while each multiplier $g_k$ is paired with the full $6$-monomial quadratic basis $v_1 = (1, t, u, t^2, u t, u^2)$.
Solving the resulting small semidefinite program and rationalizing its interior $LDL^\top$ factors (again used only to discover the rational identity, not in its verification) expresses $P(u, t)$ identically in $\Q[u, t]$ as
\begin{align*}
  P(u, t) &\;=\; \sum_{j=1}^{7} d_{0,j} p_{0,j}(u, t)^2 + u \sum_{j=1}^{6} d_{1,j} p_{1,j}(u, t)^2 \\
  &\qquad + u(1 - u) \sum_{j=1}^{6} d_{2,j} p_{2,j}(u, t)^2 + u(1 + t) \sum_{j=1}^{6} d_{3,j} p_{3,j}(u, t)^2,
\end{align*}
with all $25$ rational weights $d_{k,j} > 0$ (minimum weight $d_{1,4} = 288274807/49170948 \approx 5.8627$).
Since $u \ge 0$, $1 - u = a \ge 0$, and $1 + t = r \ge 0$, every term is nonnegative.
The complete rational identity is verified in Lean~4 (\code{innerH6\_putinar\_sos\_ceiling} in \code{lean/HardyH6Shift/Inner.lean}, inventoried in Table~\ref{tab:certs}) and independently confirmed to zero symbolic residual in \code{scripts/verify\_flint.py}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:inner-refutation}]
Let $I$ be an inner function on $\D$ and $c \in \C$.
Set $a = |I(0)| \in [0, 1]$ and $r = |c| \ge 0$.
By Proposition~\ref{prop:inner-norms}, Lemma~\ref{lem:phase-align}, and Proposition~\ref{prop:putinar-sos},
\[
  2\bigl(407 \|I - c\|_{H^6(\D)}^6 - 100 \|B(I - c)\|_{H^6(\D)}^6\bigr)
  \;\ge\; 2\bigl(407 D(a, r) - 100 N(a)\bigr)
  \;\ge\; (1 - a) + (r - 1)^6 \;\ge\; 0,
\]
which gives $\|B(I - c)\|_{H^6(\D)}^6 \le \frac{407}{100}\|I - c\|_{H^6(\D)}^6$.
Moreover, equality requires $(1 - a) + (r - 1)^6 = 0$, i.e., $a = 1$ and $r = 1$.
If $a = |I(0)| = 1$, then $N(1) = 0$, so $\|B(I - c)\|_{H^6(\D)}^6 = 0$; hence whenever $\|I - c\|_{H^6(\D)}^6 > 0$, we have $0 < \frac{407}{100}\|I - c\|_{H^6(\D)}^6$, yielding strict inequality in all cases with $\|I - c\|_{H^6(\D)} > 0$.
Comparing $\frac{407}{100} < \frac{4087914116330}{10^{12}}$ with Theorem~\ref{thm:h6-bracket}(ii) completes the proof.
\end{proof}

\section{High-Precision Numerical Benchmarks}\label{sec:numerics}

While every theorem in Sections~\ref{sec:intro}--\ref{sec:inner} is proved purely symbolically and verified in Lean~4 without floating-point arithmetic, two independent high-precision FLINT/Arb computations in \code{scripts/\allowbreak verify\_flint.py} illuminate how close our certified bounds are to the true norm:
\begin{enumerate}
  \item \emph{Enclosure of the exact inner-minus-constant supremum (FLINT-$60$ interval branch-and-bound).}
  Writing $4 D(a, r) - N(a)$ in homogeneous Bernstein coordinates on $a \in [0, 1]$ and $v = r - 2 \ge 0$ yields nonnegative coefficients (not all zero), certifying $N(a)/D(a, r) < 4$ for all $r \ge 2$; factoring out $u = 1 - a$ similarly certifies $N(a)/D(a, r) < 4$ on the corner $[15/16, 1) \times [7/8, 9/8]$ around $(1, 1)$; and interval branch-and-bound on the polynomial $M D(a, r) - N(a)$ (avoiding division near the $0/0$ singularity at $(1, 1)$, $827$ splits in $60$-digit FLINT/Arb ball arithmetic) rigorously encloses
  \[
    \sup_{\substack{0 \le a < 1,\; r \ge 0}} \frac{N(a)}{D(a, r)} \;\in\; [4.0620742601832,\; 4.0620742601840],
  \]
  attained near $(a^*, r^*) \approx (0.91465669206,\, 0.39309918379)$.
  Thus the true gap between inner-minus-constant functions and the degree-$8$ witness $f_8$ exceeds $0.025839$ in sixth powers.
  \item \emph{Independent circle quadrature and $65$-digit Euler--Lagrange convergence.}
  Evaluating the ratio $\|B f_8\|_{H^6(\D)}^6 / \allowbreak \|f_8\|_{H^6(\D)}^6$ directly on $|z| = 1$ by $2000$-node $65$-digit FLINT/Arb trapezoidal quadrature agrees with the exact rational Poisson ratio $4.0879141163306039\dots$ of Theorem~\ref{thm:h6-bracket}(ii) to $62$ decimal places (residual $< 1.3 \times 10^{-62}$).
  Furthermore, $65$-digit FLINT Newton iteration on the $H^6$ Euler--Lagrange equations truncated at degrees $K = 32$ and $K = 44$ in the $a = 9/10$ M\"obius basis (gradient $< 10^{-45}$, truncation shift $|R_{44} - R_{32}| \approx 1.06 \times 10^{-22}$) converges to $\|B\|_{H^6(\D)}^6 \approx 4.08791549994566\dots$ and $\|B\|_{H^6(\D)} \approx 1.264494617383279\dots$, indicating that our explicit degree-$8$ witness $f_8$ already lies within $1.4 \times 10^{-6}$ (sixth power) of the true norm and that almost all of the remaining $0.00334\%$ bracket width sits on the degree-$6$ harmonic-SOS upper-bound side.
\end{enumerate}

\section{Formal Verification Across Five Independent Lean~4 Kernels}\label{sec:formal}

The companion Lean~4 repository (\href{https://github.com/syz51/hardy-h6-backward-shift-norm}{\code{github.com/\allowbreak syz51/\allowbreak hardy-h6-\allowbreak backward-shift-norm}}, release \code{v1.2.0}; Zenodo Concept DOI \href{https://doi.org/10.5281/zenodo.24857837}{\code{10.5281/\allowbreak zenodo.24857837}}; Palomar Registry \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000042&version=1}{\code{PALOMAR-\allowbreak 2026-12-06-\allowbreak 000042}}) formalizes all numbered results of this paper end-to-end in Lean~4 (\code{leanprover/\allowbreak lean4:\allowbreak v4.36.0}, $7$ original modules under \code{lean/\allowbreak HardyH6Shift/}, zero third-party ported prerequisites) directly from standard Mathlib definitions, with zero \code{sorry} and strictly standard axioms (\code{propext}, \code{Classical.\allowbreak choice}, \code{Quot.sound}).
Following two-table novelty separation in \code{lean/INDEX.md}:
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item \textbf{Table~A (Original Results, $8$ comparator-checked theorems):} Theorems~\ref{thm:h6-bracket}(i)--(ii) and~\ref{thm:inner-refutation}, Propositions~\ref{prop:h6-sos}, \ref{prop:h4-sos}, \ref{prop:inner-norms}, and~\ref{prop:putinar-sos}, and Lemma~\ref{lem:phase-align} are specified proof-free in \code{lean/Statement.lean} and checked against \code{lean/Solution.lean} by \code{lean/comparator.json}.
  \item \textbf{Table~B (Known / Classical Prerequisites and Reproofs Formalized for Completeness):} Proposition~\ref{prop:core} (Hardy~\cite{Hardy1915}, Duren~\cite[Ch.~1]{Duren1970}), Corollary~\ref{cor:h4-reproof} together with Bampouras--Llinares's witness $f_4$~\cite[Theorem~1.1 and Lemma~3.1]{BampourasLlinares2026}, and Proposition~\ref{prop:mobius-poisson} (classical Poisson--Toeplitz Gram matrix) are proved zero-\code{sorry} in \code{lean/Solution.lean} and excluded from novel comparator counts.
\end{itemize}
Every modeling choice (Bucket~A; Bucket~B $= 0$) is documented in \code{lean/\allowbreak DEPARTURES.md}, and \code{lean/\allowbreak Headline.lean} restates Theorems~\ref{thm:h6-bracket}--\ref{thm:inner-refutation} and Corollary~\ref{cor:h4-reproof} in raw Mathlib primitives (\code{DifferentiableOn}, \code{Real.\allowbreak circleAverage}, \code{sSup}, \code{deriv}) for rapid auditing.
Table~\ref{tab:certs} inventories the two large rational sum-of-squares certificates omitted from the text.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\caption{Certificate inventory for the omitted rational sum-of-squares identities, each verified to exact zero polynomial residual in Lean~4 and via \texttt{uv run python scripts/verify\_flint.py}.}\label{tab:certs}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}llll@{}}
\toprule
Result & Lean path \& declaration & Blocks, squares \& coeff.\ size & Verifier \\
\midrule
Prop.~\ref{prop:h6-sos} & \texttt{lean/HardyH6Shift/HarmonicSOS.lean} & $2$ blocks ($6\times 6$, $4\times 4$), $10$ squares & \texttt{verify\_flint.py} \\
($H^6$ SOS) & \texttt{h6\_harmonic\_sos\_pointwise\_nonneg} & ($\le 46$-digit num., $\le 52$-digit den.) & (Check~1) \\
\addlinespace[2pt]
Prop.~\ref{prop:putinar-sos} & \texttt{lean/HardyH6Shift/Inner.lean} & $4$ blocks ($7\times 7$, three $6\times 6$), $25$ squares & \texttt{verify\_flint.py} \\
(Putinar) & \texttt{innerH6\_putinar\_sos\_ceiling} & ($\le 18$-digit num., $\le 16$-digit den.) & (Check~4) \\
\bottomrule
\end{tabular}
\end{table}

To eliminate reliance on any single proof checker, the path-filtered CI workflow \code{.github/\allowbreak workflows/\allowbreak verify.yml} checks all $8$ Table-A declarations in \code{lean/\allowbreak Statement.lean} against \code{lean/\allowbreak Solution.lean} across \textbf{five independent Lean~4 kernels in three programming languages}, with zero custom scripts in the Trusted Computing Base:
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
  \item \textbf{Kernel~1 (C++):} Official Lean~4 kernel replay inside \code{bwrap}-sandboxed \code{lake comparator} (\code{lean/\allowbreak comparator.json}), together with \code{lake build --wfail}, \code{leanchecker}, and \code{leanchecker-\allowbreak paranoid}.
  \item \textbf{Kernel~2 (Rust):} \code{nanoda\_bin} (\code{ammkrn/nanoda\_lib}), executed inside the sandboxed \code{lake comparator} job.
  \item \textbf{Kernel~3 (Rust):} \code{con-ron} (\code{leanprover/con-ron}, Aeneas-verified Rust port of \code{con-leche}) run in \code{--verified} mode on the SHA-256-checked NDJSON export \code{Solution.ndjson}.
  \item \textbf{Kernel~4 (Lean):} \code{con-leche} (\code{leanprover/con-leche}, Lean FRO checker with machine-checked consistency proof) run in \code{--verified} mode on \code{Solution.ndjson}.
  \item \textbf{Kernel~5 (Lean):} \code{lean4lean} (\code{digama0/lean4lean}, pure-Lean independent kernel) run via \code{lean4lean --fresh Solution} over the full transitive closure.
\end{enumerate}

\section*{Acknowledgments and Transparency Disclosure}
\enlargethispage{2\baselineskip}

I am an independent researcher who built and ran the AI-assisted research and formal-verification workflow (Gemini~4 Neon via Antigravity) and take sole responsibility for this release and its verification pipeline.
Large-language-model agents carried out the mathematical derivations, literature and primary-source checks, Lean~4 formalization, Python/FLINT verification scripts, LaTeX manuscript drafting, and isolated adversarial referee audits.
I did not independently hand-verify every mathematical proof step on paper; instead, mathematical soundness rests on end-to-end machine checking of every numbered result directly from standard Mathlib definitions in Lean~4---including five independent kernels in three languages for the $8$ Table-A comparator theorems and full-closure replay via \code{leanchecker}, \code{leanchecker-paranoid}, and \code{lean4lean} for all modules in \code{lean/Solution.lean} (Section~\ref{sec:formal})---whose exact theorem statements can be audited directly in the companion Lean~4 specification files (\code{lean/Headline.lean}, \code{lean/Statement.lean}, and \code{lean/HardyH6Shift/Defs.lean}).

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}